\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={CF Dependence P02},pdfsubject={DOI: 10.5281/zenodo.23355597},pdfkeywords={CF Dependence, P02, 10.5281/zenodo.23355597}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newcommand{\E}{\mathbb E}\newcommand{\R}{\mathbb R}
\newcommand{\ph}{\varphi}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\dd}{\,\mathrm d}

\title{The price of prescribed marginals in characteristic-function dependence:\\ phase contact and complete mixability}
\author{Alexandr Martinevski\\
\small Independent Researcher, Lithuania\\
\small \href{mailto:math@a-martinevski.com}{\texttt{math@a-martinevski.com}}\\
\small ORCID: \href{https://orcid.org/0009-0000-4230-4414}{0009-0000-4230-4414}}
\date{13 October 2026}
\begin{document}
\maketitle
\noindent\small\textbf{Zenodo version DOI:} \href{https://doi.org/10.5281/zenodo.23355597}{10.5281/zenodo.23355597}\normalsize\par\smallskip
\begin{abstract}
We study the largest characteristic-function factorization defect when all
one-dimensional marginals are prescribed and identical. For symmetric
marginals, a convex-order bound and a supporting line to cosine reduce the
problem to a scalar phase profile. Under a positive strictly log-concave
local Fourier regime, a spectral gap, and linear anti-concentration at zero,
this profile is an upper bound in every sufficiently large dimension.
It is attained exactly when the absolute-value marginal admits a coupling
with constant sum. The same mechanism gives finite-dimensional results:
exactness for uniform marginals in every dimension at least three, a strict
gap for Gaussian marginals in every such dimension, and exact thresholds
four and five for the quadratic and cubic B-spline laws. A median-stratified
construction supplies a first-order lower bound without symmetry and,
in the symmetric regime, determines the first asymptotic price of fixing
the marginal. Higher normalized cumulants distinguish the scalar profiles
at successively finer orders. Throughout, the scalar upper profile is
kept separate from the true coupling optimum.
\end{abstract}

\section{The question: an upper bound is not yet an attainable coupling}
For a probability law $F$ on $\R$, let $\Pi_d(F)$ be the set of joint
probability laws on $\R^d$ whose coordinate marginals are all $F$. Define
\begin{equation}\label{eq:Kd}
 K_d(F)=\sup_{P\in\Pi_d(F)}\sup_{t\in\R^d}
 \left|\E_Pe^{i\sum_jt_jX_j}-\prod_{j=1}^d\ph_F(t_j)\right|.
\end{equation}
Neither the coupling nor the frequency vector is restricted to be
symmetric. In particular, equal frequencies are a conclusion in an
equality case, not part of the definition.
The sup-norm Fourier defect has been studied as a dependence measure
\cite{Daniusis}. Here the question is its sharp population value under
constraints on the \emph{entire marginal law}, rather than only its
mean or a selected Fourier coefficient.

Our reference point is the \emph{unrestricted} sharp constant
from the prescribed-mean profile proved in
\cite{MartinevskiProfile}:
\begin{equation}\label{eq:universal-cited}
 C_d=\sup_{|Z_1|=\cdots=|Z_d|=1}
 \left|\E\prod_{j=1}^d Z_j-\prod_{j=1}^d\E Z_j\right|
 =\max_{0\le\theta\le\pi/d}
 \{\cos^d\theta-\cos(d\theta)\},\qquad d\ge3.
\end{equation}
The same reference establishes its equality classification and
\(C_d=2-\pi^2/(2d)+O(d^{-2})\). We use these facts by citation;
we do not repeat their proofs. Our contribution here concerns what
remains possible when the \emph{entire marginal distribution} is fixed.

Constant-sum couplings are a classical part of the theory of distributions
with prescribed marginals. Complete mixability characterizes some convex
minimization problems \cite{WangWang,WangSurvey}; bounded-sum
constructions from extreme negative dependence \cite{WangWangEND}
are relevant precursors of our asymptotic concentration argument. Its relation to negative
dependence and multimarginal transport has also been studied
\cite{KoikeLinWang}. Our objective is oscillatory, and optimization over
all frequencies creates an additional obstacle. We must first exclude
remote frequencies and nonzero phase shifts before the constant-sum
geometry can characterize equality.

Except where explicitly stated otherwise, $F$ is symmetric about zero,
$X\sim F$, and $m=\E|X|\in(0,\infty)$. Its characteristic function
$\ph$ is real and even. Set
\begin{equation}\label{eq:profile}
 P_d(x)=\ph\left(\frac{x}{dm}\right)^d,\qquad
 G_d(x)=P_d(x)-\cos x,\qquad
 \kappa_d(F)=\sup_{x\ge0}G_d(x).
\end{equation}
The letter $P_d$ in \eqref{eq:profile} denotes a scalar function;
a joint probability law is written simply as $P$.
Translation and nonzero scaling of the marginal do not change $K_d$:
the translation gives a common unit phase to the two terms in
\eqref{eq:Kd}, and scaling is absorbed by the frequencies.
We may therefore use centered, conveniently scaled representatives.

\begin{definition}
A nonnegative law $H$ with mean $m$ is \emph{$d$-completely mixable}
if there exist $Y_1,\ldots,Y_d\sim H$ with
$\sum_jY_j=dm$ almost surely. The variables need not be independent.
\end{definition}

If $|X|$ is $d$-completely mixable, an independent fair sign $\varepsilon$
and $X_j=\varepsilon Y_j$ give, at $t_j=x/(dm)$,
\[
 \E e^{i\sum_jt_jX_j}=\cos x.
\]
Thus $K_d(F)\ge\kappa_d(F)$ in this case. The difficult direction is the
upper bound for \emph{every} coupling and frequency vector, followed by
necessity of this construction.

Our main theorem assumes a positive strictly log-concave Fourier
neighborhood, a spectral gap outside that neighborhood, and linear
anti-concentration of $|X|$ at zero. For sufficiently large $d$,
it proves $K_d(F)\le\kappa_d(F)$, with equality precisely when $|X|$
is $d$-completely mixable (Theorem~\ref{thm:eventual}).
The finite-dimensional examples in Section~\ref{sec:models} show both
exactness and strict non-attainment, including a genuine change of
threshold between two closely related densities.

The proof uses one natural contact. The supporting line to cosine
that also meets $(0,1)$ touches at the unique
\[
 a\in(\pi/2,\pi),\qquad \cos a+a\sin a=1.
\]
A convex-order estimate controls the cost of a phase shift, while
logarithmic concavity controls the product of marginal Fourier values.
At equality, the tangent forces a two-valued sum; equality in the
ordinary triangle inequality then forces a constant sum of moduli.
This separates the analytic upper bound from its probabilistic realization.

For orientation, if $F$ is Rajchman, meaning $\ph_F(t)\to0$ as
$|t|\to\infty$, then $K_2(F)=1$. The upper bound is complex
Cauchy--Schwarz. The coupling $X_1=X_2$ at $(t,-t)$ gives
$1-|\ph_F(t)|^2\to1$. The nontrivial dimensional distinctions below
therefore start at $d=3$.
\section{The exact phase-reduction mechanism}
For a fixed coupling and frequency vector, write
\[
 \Delta=\E e^{i\sum_j t_jX_j}-\prod_j\ph(t_j).
\]
All upper bounds below hold for arbitrary such couplings.
\subsection{The natural contact}
The contact is determined by cosine itself, rather than by a numerical cutoff. It converts an oscillatory expectation into an absolute first-moment cost.
\begin{lemma}[Cosine contact]\label{lem:contact}
There is a unique $a\in(\pi/2,\pi)$ such that
\begin{equation}\label{eq:a}\cos a+a\sin a=1\qquad\text{equivalently}\qquad \tan(a/2)=a.
\end{equation}
For every $c\in[a,\pi]$ and $y\in\R$,
\begin{equation}\label{eq:tangent}
\cos y\ge\cos c-\sin c\,(|y|-c).
\end{equation}
If $c\in(a,\pi)$, equality in \eqref{eq:tangent} holds only for $|y|=c$.
\end{lemma}
\begin{proof}
The function $u\mapsto\cos u+u\sin u$ strictly decreases on $(\pi/2,\pi)$, because its derivative is $u\cos u<0$, from a value above $1$ to $-1$; hence $a$ exists uniquely. On $[0,a]$ the line $1-u\sin a$ lies below $\cos u$: the difference vanishes at $0,a$ and has derivative $\sin a-\sin u$, positive before $u=\pi-a$ and negative afterward. On $[a,\pi]$ cosine is convex, and beyond $\pi$ the constant $-1$ is a lower bound. Thus the function equal to $1-u\sin a$ on $[0,a]$, $\cos u$ on $[a,\pi]$, and $-1$ on $[\pi,\infty)$ is convex and bounded above by cosine. Every tangent at $c\in[a,\pi]$ lies below that convex function. Strictness away from $u=c$ for $a<c<\pi$ follows from strict
convexity on $(a,\pi)$ together with the strict separation of the
tangent at $c$ from the supporting line at zero. At $c=a$ the
contact at zero is not strict.
\end{proof}

\subsection{From arbitrary couplings to one-dimensional budgets}
\begin{lemma}[Convex order and phase cost]\label{lem:order}
Let $t_j\in\R$, $T=\sum_j|t_j|$, $S=\sum_jt_jX_j$, where the $X_j$ have the same symmetric marginal $F$ but an arbitrary coupling. Then $S\le_{\mathrm{cx}}TX$; in particular, for each $\beta\in\R$,
\begin{equation}\label{eq:order}
\E|S-\beta|\le\E|TX-\beta|=Tm+h_T(|\beta|),\quad
h_T(b)=T\E\left(\frac bT-|X|\right)_+.
\end{equation}
When $T=0$, the defect is zero. For $T>0$, $h_T(b)\le b$. If for some $L,u_0>0$,
\begin{equation}\label{eq:anti}
\mathbb P(|X|\le u)\le Lu\qquad(0<u\le u_0),
\end{equation}
then for $0\le b\le Tu_0$,
\begin{equation}\label{eq:quadratic}
h_T(b)\le\frac{L}{2T}b^2.
\end{equation}
\end{lemma}
\begin{proof}
For $T>0$, put $a_j=|t_j|/T$ and $Y_j=\operatorname{sign}(t_j)X_j$;
choose the sign arbitrarily if $t_j=0$. Symmetry gives $Y_j\sim F$.
For every convex $\psi$ for which the expectations exist, Jensen gives
\[
 \E\psi(S)=\E\psi\left(\sum_ja_jTY_j\right)
 \le\sum_ja_j\E\psi(TY_j)=\E\psi(TX).
\]
No independence or rearrangement is used. Conditional on $|X|$,
\[
 \tfrac12\bigl(|T|X|-b|+|T|X|+b|\bigr)-T|X|
 =(b-T|X|)_+.
\]
This gives the stop-loss identity and
$h_T(b)=T\int_0^{b/T}\mathbb P(|X|\le u)\dd u$.
The two upper bounds follow by integration.
\end{proof}

\begin{lemma}[Global scalar envelope]\label{lem:envelope}
Let $S$ have any law dominated by $TX$ in convex order, where
$T>0$ and $x=mT\le\pi$, and fix any real number $p\ge0$.
Put $c=\max\{x,a\}$, independently of the phase variable. Then
\begin{equation}\label{eq:envelope}
\left|\E e^{iS}-p\right|\le
\sup_{0\le\beta\le\pi}\min\left\{1+p\cos\beta,\,
-\cos c+\sin c\,[x-c+h_T(\beta)]+p\cos\beta\right\}.
\end{equation}
In particular, this applies to $S=\sum_jt_jX_j$ under any coupling
and to $p=\prod_j\varphi(t_j)$ whenever that product is nonnegative.
\end{lemma}
\begin{proof}
For any complex $w$, $|w-p|=\max_{|\beta|\le\pi}\{-\mathrm{Re}(e^{-i\beta}w)+p\cos\beta\}$. The bound on $\E|S-\beta|$ is even in $\beta$, so the two signs give the same scalar upper bound, even for a nonsymmetric joint law. The trivial bound $-\E\cos(S-\beta)\le1$ gives the first branch. Apply \eqref{eq:tangent} to $S-\beta$, take expectations and use the defining convex-order bound $\E|S-\beta|\le\E|TX-\beta|$ (the general form of~\eqref{eq:order}) to obtain the second. No symmetry of the \emph{joint} coupling is assumed.
\end{proof}

The passage from non-attainment to a strict gap needs a compactness
argument; failure of one construction alone is insufficient.
\begin{lemma}[Compactness above the escape level]\label{lem:attainment}
If $F$ is Rajchman and $K_d(F)>1$, a coupling and a finite frequency
vector attain $K_d(F)$.
More generally, the same conclusion at a proposed value $V$ holds
if any vector with $\max_j|t_j|\ge R$ has defect at most $b<V$.
\end{lemma}
\begin{proof}
In the Rajchman case, an unbounded frequency sequence has, after taking
a subsequence, a coordinate whose marginal Fourier modulus tends to
zero. The defect is at most one plus the product of these moduli,
and hence has upper limit at most one. Frequencies in a maximizing
sequence above one are therefore bounded. The asserted uniform bound
serves the same purpose in the second case. Fixed-marginal couplings
are tight and weakly closed, hence weakly compact. The Fourier objective
is continuous when both a bounded frequency vector and its coupling
converge: restrict first to a compact state-space box, use uniform
continuity there, and bound the complement by the fixed marginal tails.
A convergent subsequence attains the supremum.
\end{proof}
\section{Eventual upper bound and its exact equality mechanism}
The three assumptions below have distinct jobs. Local log-concavity
compares unequal frequencies; the spectral gap rules out distant
coordinates; anti-concentration makes a small phase shift quadratically
expensive near the limiting contact. No density monotonicity or bounded
support is assumed.
\begin{theorem}[Local-regime fixed-marginal principle]\label{thm:eventual}
Let $F$ be symmetric and nondegenerate, with $m=\E|X|\in(0,\infty)$. Assume:
\begin{enumerate}
\item[(A1)] there exists $r>0$ such that $\varphi(t)>0$ and $\log\varphi(t)$ is \emph{strictly concave} on $[0,r]$;
\item[(A2)] $\displaystyle q_r:=\sup_{|t|\ge r}|\varphi(t)|<1$;
\item[(A3)] the local small-ball bound \eqref{eq:anti} holds for some $L,u_0>0$.
\end{enumerate}
Then there exists $d_0(F)\ge3$ such that, for every integer $d\ge d_0(F)$,
\begin{equation}\label{eq:upper}K_d(F)\le\kappa_d(F),\end{equation}
and moreover
\begin{equation}\label{eq:iff}
\boxed{\ K_d(F)=\kappa_d(F)\quad\Longleftrightarrow\quad |X|\text{ is }d\text{-completely mixable}.\ }
\end{equation}
All maximizing frequency vectors in the equality case have equal, nonzero absolute coordinates, and the corresponding maximizing sum has only two possible values, of equal absolute magnitude.
\end{theorem}
\begin{proof}
We separate localization, phase control, and equality.

\emph{The profile localizes at the first contact; uniqueness is not needed.}
Since $F$ is symmetric and integrable, $\varphi'(0)=0$ and $\varphi(u)=1+o(u)$. Therefore $P_d(x)\to1$ uniformly for $x$ in every fixed compact interval, and $G_d(\pi)=1+P_d(\pi)\to2$. Strict concavity in (A1) and evenness imply that $\varphi$ is strictly decreasing on $(0,r]$. When $x\in[\pi,dmr]$, one has $G_d(x)\le1+P_d(x)\le1+P_d(\pi)$. When $x\ge dmr$, assumption (A2) gives $G_d(x)\le1+q_r^d$. For all sufficiently large $d$, the latter is less than $G_d(\pi)$. Consequently the global profile maximum lies in $[0,\pi]$; by uniform convergence and uniqueness of the maximum of $1-\cos x$ on this interval, all its maximizers converge to $\pi$. In addition,
\[
G_d'(\pi)=\frac1m\,\varphi(\pi/(dm))^{d-1}\varphi'(\pi/(dm))<0,
\]
so the maximizer $x_d$ belongs to $(a,\pi)$ for large $d$ and $\kappa_d(F)>1+P_d(\pi)>1$.

\emph{Frequency reduction.}
For arbitrary signed frequencies replace $X_j$ by $\mathrm{sign}(t_j)X_j$ and assume $t_j\ge0$. If some $t_j\ge r$, then $|p|\le q_r$ and the defect is at most $1+q_r<\kappa_d(F)$ for all sufficiently large $d$. Otherwise each $t_j<r$, so $0<p\le P_d(x)$ by Jensen's inequality for $\log\varphi$; here $x=m\sum t_j$. Put
\[
R(T,p)=\sup\{ |\E e^{iZ}-p|:Z\le_{\mathrm{cx}}TX\}.
\]
It is convex in $p$, $R(T,0)\le1$, hence
\[
R(T,p)\le \max\{1,R(T,P_d(x))\}.
\]
If $x>\pi$, then $R(T,p)\le1+p\le1+P_d(x)\le1+P_d(\pi)<\kappa_d(F)$, because $x/(dm)<r$. Thus only $0<x\le\pi$ remains.

\emph{A limiting envelope with a single contact.}
By Lemma~\ref{lem:order}, $h_T(\beta)\le\beta$. Hence Lemma~\ref{lem:envelope} is bounded above by the coarser continuous envelope
\begin{equation}\label{eq:Bbar}
\overline B_d(x,\beta)=\min\{1+P_d(x)\cos\beta,\,
-\cos c+\sin c\,(x-c+\beta)+P_d(x)\cos\beta\},
\quad c=\max\{x,a\}.
\end{equation}
For $\beta\in[\pi/2,\pi]$ its first branch is at most $1<\kappa_d(F)$. On $[0,\pi]\times[0,\pi/2]$, $\overline B_d$ converges uniformly to $\overline B_\infty$, obtained by replacing $P_d$ by $1$. The limit equals $2$ \emph{only} at $(x,\beta)=(\pi,0)$: if $\beta>0$ the first branch is less than $2$; if $\beta=0$ and $x\le a$, the second branch is $x\sin a\le a\sin a<2$; if $\beta=0$ and $a\le x<\pi$, it is $1-\cos x<2$. It follows by compactness that potential violations for arbitrarily large $d$ must approach this single natural contact $(\pi,0)$.

\emph{Strict quadratic control near the contact.}
Write $T=x/m$. By (A3), when $(x,\beta)$ is sufficiently close to $(\pi,0)$,
\[
h_T(\beta)\le\frac{Lm}{2x}\beta^2.
\]
Since $\sin x\to0$, $P_d(x)\to1$ uniformly near $\pi$, and
$1-\cos\beta\ge (4/\pi^2)\beta^2$ for $0\le\beta\le\pi/2$, there is a neighborhood of $(\pi,0)$, chosen small enough that $\beta\le Tu_0$, and an integer $d_0$ for which, whenever $\beta>0$,
\begin{equation}\label{eq:strictphase}
\sin x\,h_T(\beta)<P_d(x)(1-\cos\beta).
\end{equation}
Here $x\in(a,\pi]$; insert \eqref{eq:strictphase} in the second branch of \eqref{eq:envelope} to obtain
\[
-\cos x+\sin x\,h_T(\beta)+P_d(x)\cos\beta<P_d(x)-\cos x\le\kappa_d(F).
\]
For $\beta=0$ the same estimate is non-strict and equals $G_d(x)\le\kappa_d(F)$. Off the contact neighborhood, uniform convergence of \eqref{eq:Bbar} gives a strict gap below $2$, hence below $\kappa_d(F)$ for large $d$. This proves \eqref{eq:upper}.

\emph{Sufficiency of complete mixability.}
If $Y_1,\dots,Y_d\stackrel{d}{=}|X|$ satisfy $\sum Y_j=dm$ almost surely, take an independent common symmetric sign $\varepsilon$ and put $X_j=\varepsilon Y_j$. For equal frequencies $t_j=x_d/(dm)$ the joint characteristic function equals $\cos x_d$, while the product of marginal characteristic functions is $P_d(x_d)$. Thus $K_d(F)\ge\kappa_d(F)$.

\emph{Necessity.}
Suppose $K_d(F)=\kappa_d(F)$ for a sufficiently large fixed $d$. A maximizing pair exists by Lemma~\ref{lem:attainment}: the strict bound $1+q_r<\kappa_d(F)$ confines a maximizing sequence to the frequency cube.

The preceding strict estimates exclude a frequency outside $[0,r)$, $x>\pi$, every point away from the contact neighborhood, and every phase $\beta>0$. Moreover the convex interpolation bound is \emph{strict} when $p<P_d(x)$, because $R(T,0)\le1<\kappa_d(F)$; hence strict concavity of $\log\varphi$ forces $|t_1|=\cdots=|t_d|=x/(dm)$. Equality must hold in the supporting-line inequality \eqref{eq:tangent} at $c=x\in(a,\pi)$, with $\beta=0$. Lemma~\ref{lem:contact} then gives $|S|=x$ almost surely. But $\E\sum_j|t_jX_j|=x$ and $|S|\le\sum_j|t_jX_j|$; equality of expectations makes $\sum_j|t_jX_j|=x$ a.s. Equal nonzero frequencies give $\sum_j|X_j|=dm$ a.s., proving complete mixability. Since $\E S=0$ and $S\in\{-x,x\}$, the two sum values have equal probabilities. Coordinate signs agree after the deterministic frequency-sign changes; independence of that common sign from all the moduli is not asserted for every optimizer.
\end{proof}

\begin{corollary}[Bounded densities; Gaussian nonattainment eventually]\label{cor:bounded}
If $F$ is symmetric, nondegenerate, has a bounded density and finite positive variance, then assumptions (A1)--(A3) hold. Hence \eqref{eq:upper} and \eqref{eq:iff} hold for all sufficiently large $d$. In particular, for a nondegenerate Gaussian law, $K_d(F)<\kappa_d(F)$ in every sufficiently large dimension.
If, in addition, the symmetric density is bounded, supported on
$[-B,B]$, and nonincreasing on $[0,B]$, then
$K_d(F)=\kappa_d(F)$ for every sufficiently large $d$.
\end{corollary}
\begin{proof}
Finite variance gives $(\log\varphi)''(0)=-\operatorname{Var}(X)<0$, so strict local concavity holds. Absolute continuity gives $|\varphi(t)|<1$ for every $t\ne0$, and the Riemann--Lebesgue lemma implies $\varphi(t)\to0$ at infinity; together they give (A2). If $\|f\|_\infty<\infty$ then $\mathbb P(|X|\le u)\le2\|f\|_\infty u$. For Gaussian $|X|$ has unbounded support and therefore cannot have a finite constant sum of nonnegative copies.
For the bounded monotone case, $|X|$ has decreasing density on $[0,B]$.
The monotone-density theorem~\cite[Theorem~2.4]{WangWang} supplies
complete mixability as soon as $dm\ge B$ (and $d\ge2$).
This holds eventually and proves the last assertion. The boundedness
assumption is needed for the local anti-concentration hypothesis (A3);
a monotone density diverging at zero need not satisfy (A3), and
no claim for that larger class is made here. For example,
$f(y)=|y|^{-1/2}/4$ on $[-1,1]$ has
$\Pr(|X|\le u)=\sqrt u$ and violates (A3), although it
is decreasing on the positive half-line.
\end{proof}

The theorem asserts existence of a sufficient dimension, not the least
one. A finite-dimensional result requires a quantitative phase bound
and a separate treatment of all spectral side lobes. The next section
performs those steps for representative laws.
\section{Three finite-dimensional outcomes of the same contact}\label{sec:models}
The eventual theorem separates the mechanism from the special shape of
$F$. To see what the finite-dimensional part requires, we retain three
contrasting examples: a law whose modulus is mixable in every dimension,
a law whose modulus is never mixable, and two compactly supported laws
whose mixability begins at different exact dimensions.

\begin{theorem}[Uniform, Gaussian, and spline marginals]\label{thm:models}
All suprema below are over every coupling and every signed frequency
vector, with integer $d\ge3$.
\begin{enumerate}
\item For $F=\mathrm{Unif}[-1,1]$,
\[
 K_d(F)=\kappa_d(F)=\max_{0\le x\le\pi}
 \{\sinc(2x/d)^d-\cos x\}.
\]
\item For $F=N(0,1)$,
\[
 K_d(F)<\kappa_d(F)=\max_{0\le x\le\pi}
 \{e^{-\pi x^2/(4d)}-\cos x\}.
\]
\item Let $F_j$ be the law of a sum of $j$ independent
$\mathrm{Unif}[-1/2,1/2]$ variables, with $j=3,4$, and write
$m_3=13/32$, $m_4=7/15$. Then
\[
 K_d(F_j)\le\kappa_d(F_j)=\max_{0\le x\le\pi}
 \left\{\sinc\left(\frac{x}{2dm_j}\right)^{jd}-\cos x\right\}.
\]
For $F_3$ equality holds exactly for $d\ge4$; for $F_4$ it holds
exactly for $d\ge5$. The inequalities in the remaining dimensions
$d\ge3$ are strict.
\end{enumerate}
Here $\sinc t=\sin t/t$ with its continuous value at zero.
\end{theorem}

The analytic work is to show that phase shifts and remote lobes do
not improve the scalar profile. We state the common sufficient test
before using it. Write $\eta=\sin a$, where $a$ is the contact of
Lemma~\ref{lem:contact}. In the finite-model appendices we also write
$h_x(\beta):=h_{x/m}(\beta)$, using the phase budget $x=mT$
rather than the frequency budget $T$ as its subscript.

\begin{lemma}[A finite phase-window test]\label{lem:window}
Suppose that $F$ has a bounded symmetric density satisfying
$f(y)\le f(0)<\infty$ for almost every $y$, and put
$\gamma=mf(0)>0$, $b=\pi\sqrt\gamma/2<a$.
Assume the first positive lobe of $\varphi$ is strictly log-concave,
and $P_d$ is positive and log-concave on $[0,\pi]$. If
\begin{align}
 &\eta b+\eta^2\pi^2/16<1, \label{eq:win1}\\
 &\eta+P_d'(x)>0 \quad (b\le x\le a),\label{eq:win2}\\
 &\frac{\eta\gamma}{xP_d(x)}<\frac4{\pi^2}
                  \quad(b\le x\le a),\label{eq:win3}\\
 &\frac{\gamma\sin x}{xP_d(x)}<\frac4{\pi^2}
                  \quad(a\le x\le\pi),\label{eq:win4}
\end{align}
then the first positive log-concave lobe, with budget $x\le\pi$,
has defect at most $\kappa_d(F)$, strictly below it at a nonzero
phase shift whenever equality at a height greater than one is possible.
\end{lemma}
\begin{proof}
The density bound gives $h_T(\beta)\le\gamma\beta^2/x$ and
always $h_T(\beta)\le\beta$. For $\beta\ge\pi/2$ the trivial
branch of Lemma~\ref{lem:envelope} is at most one. On $[0,\pi/2]$,
\[
 1-\cos\beta\ge4\beta^2/\pi^2,
\]
because $\sin(\beta/2)$ lies above its chord on $[0,\pi/4]$.
If $x<b$, replace the product by its endpoint $P_d(x)\le1$ and use
$h_T\le\beta$. The supporting line at $a$ leaves
$\eta x+\eta\beta-4\beta^2/\pi^2$, whose maximum is bounded
by \eqref{eq:win1}. For $b\le x\le a$, condition
\eqref{eq:win3} absorbs the shift, leaving
$-1+\eta x+P_d(x)$. This increases by \eqref{eq:win2} to
$P_d(a)-\cos a$. For $a\le x\le\pi$, \eqref{eq:win4}
leaves $P_d(x)-\cos x$. A product smaller than $P_d(x)$ is
handled by convex interpolation with the zero-product endpoint,
whose bound is one. Strictness of phase absorption is preserved.
\end{proof}

\begin{lemma}[Equality after global frequency control]\label{lem:finite-equality}
Suppose a global upper bound $K_d(F)\le\kappa_d(F)>1$ has been
proved for a Rajchman law with a strictly log-concave positive lobe.
Suppose all exterior bounds and all nonzero phase shifts are strict,
$-1+\eta x+P_d(x)<\kappa_d(F)$ on the intermediate window
$b\le x\le a$ of Lemma~\ref{lem:window}, and every maximizing
scalar contact lies in $(a,\pi)$. Then equality
holds if and only if $|X|$ is $d$-completely mixable.
\end{lemma}
\begin{proof}
In the finite phase-window applications, the intermediate strict-gap
hypothesis follows from \eqref{eq:win2}: the function
$-1+\eta x+P_d(x)$ increases up to $G_d(a)$, while
$G_d'(a)=P_d'(a)+\eta>0$ implies
$G_d(a)<\kappa_d(F)$.
The common-sign construction proves sufficiency. If equality holds,
Lemma~\ref{lem:attainment} supplies a maximizer. Strict frequency
Jensen and convex interpolation force equal nonzero absolute frequencies;
strict phase absorption forces shift zero. Strict tangent contact gives
$|S|=x$. Since $|S|\le\sum_j|t_jX_j|$ and both expectations are $x$,
there is equality almost surely. Consequently $\sum_j|X_j|=dm$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:models}]
Appendices~\ref{app:uniform}--\ref{app:splines} establish the central
window, global frequency bounds, and maximizing contact for the stated
laws. It remains to identify their equality geometry.

For the uniform law, $|X|$ is uniform on $[0,1]$ and is completely
mixable for every $d\ge2$. Here is an explicit construction. Pairs
$(V,1-V)$ have constant sum. For three coordinates take
\[
 V_1=V,\quad V_2=(V+1/2)\bmod1,\quad V_3=3/2-V_1-V_2,
 \qquad V\sim\mathrm{Unif}[0,1].
\]
Each coordinate is uniform and the sum is $3/2$; this follows directly
on the two halves of $[0,1]$. Every $d\ge2$ is a sum of twos and
threes. Combining these blocks gives a constant total sum.

A Gaussian modulus has unbounded support. A nonnegative constant-sum
coupling would bound each coordinate, so it cannot exist. Compactness
and Lemma~\ref{lem:finite-equality}, not merely failure of a chosen
construction, give the strict gap.

For the spline laws, $|X_j|$ has a decreasing density on $[0,j/2]$.
The monotone-density mixability theorem \cite[Theorem~2.4]{WangWang},
also stated in \cite[Section~2.2(b)]{WangSurvey}, implies exact
mixability when $dm_j\ge j/2$. The two-sided support/mean criterion quoted in the survey has a
second inequality, which is automatic here since
$m_j\le j/4$ and $d\ge2$; it is not an additional hypothesis
of Theorem~2.4 of \cite{WangWang}.
Necessity follows from the support endpoint of a nonnegative
constant-sum coupling. The ratios are
\[
 \frac{3/2}{m_3}=\frac{48}{13},\qquad
 \frac{2}{m_4}=\frac{30}{7}.
\]
Thus the first allowed integer dimensions are four and five.
The values of $m_j$, decreasing densities and analytic upper bounds
are verified in Appendix~\ref{app:splines}.
\end{proof}

These examples distinguish a sharp phase profile from a sharp value
of $K_d$. In particular, the Gaussian statement does not compute
$K_d$ exactly. Conversely, the spline thresholds come from a
necessary support--mean balance, not a fitted numerical cutoff.
\section{The asymptotic price of the marginal law}\label{sec:asymptotic}
The next argument is useful because it does not use the preceding phase-envelope upper bound. Its object is a general law on the line, not necessarily symmetric.

\subsection*{A frequency-local quadratic residual bound}
The first-order asymptotics below do not ask how tightly the sum of
absolute values can be concentrated. At one prescribed frequency, this
question has a simple answer which does not require a phase-envelope
upper bound. The global distinction is important: a profile maximizer
must be localized before this estimate gives a uniform rate.

Let $\mu=\mathcal L(|X|)$, $m=\E|X|>0$, and define the least quadratic
constant-sum residual
\[
 J_{d,2}(\mu)=\inf_{Y_1,\ldots,Y_d\sim\mu}
 \left(\E\left|\sum_{j=1}^dY_j-dm\right|^2\right)^{1/2}.
\]

\begin{theorem}[Quadratic residual at a selected phase]
\label{thm:frequency-residual}
Let $F$ be symmetric and have finite second moment. For every $d\ge2$
and every $x\ge0$,
\begin{equation}\label{eq:local-residual}
 K_d(F)\ge G_d(x)-\frac{x^2}{2d^2m^2}J_{d,2}(\mu)^2.
\end{equation}
Consequently, without any global phase assumption,
\begin{equation}\label{eq:profile-residual-inf}
 \kappa_d(F)-K_d(F)\le
 \inf_{x\ge0}\left\{\kappa_d(F)-G_d(x)
       +\frac{x^2}{2d^2m^2}J_{d,2}(\mu)^2\right\}.
\end{equation}
In particular, if $K_d(F)\le\kappa_d(F)$ has been proved and a
scalar maximizer $x_d$ exists, then
\begin{equation}\label{eq:conditional-quadratic-gap}
 0\le\kappa_d(F)-K_d(F)
 \le\frac{x_d^2}{2d^2m^2}J_{d,2}(\mu)^2.
\end{equation}
\end{theorem}
\begin{proof}
Choose an arbitrary coupling $Y_j\sim\mu$ and an independent fair
sign $\varepsilon$. Then $X_j=\varepsilon Y_j\sim F$.
At equal frequencies $t=x/(dm)$ the product of the marginal
characteristic functions is $P_d(x)$, while the joint characteristic
function is $\E\cos(x+u)$, with
$u=t(\sum_jY_j-dm)$ and $\E u=0$.
The global second-order inequality
\[
 \cos(x+u)\le\cos x-u\sin x+\tfrac12u^2
\]
therefore yields
$\E\cos(x+u)\le\cos x+\tfrac12\E u^2$.
Since $|z|\ge z$ for real $z$, the Fourier defect of this coupling is
at least $P_d(x)-\E\cos(x+u)$, proving
\eqref{eq:local-residual}. Taking couplings that approach the
infimum proves the statement without presuming existence of an
$L^2$-optimal coupling. Subtracting from the scalar supremum gives
\eqref{eq:profile-residual-inf} and, after localization,
\eqref{eq:conditional-quadratic-gap}.
\end{proof}

\begin{corollary}[A bounded-support quantitative price]
\label{cor:bounded-quadratic-price}
Assume $0\le|X|\le B$ almost surely. Then
$J_{d,2}(\mu)\le B$ for every $d$. Consequently, in any regime
where $K_d(F)\le\kappa_d(F)$ and the scalar supremum is achieved in
$[0,L]$,
\[
 0\le\kappa_d(F)-K_d(F)\le\frac{L^2B^2}{2d^2m^2}.
\]
In particular, under (A1)--(A3) the profile localization established
in Theorem~\ref{thm:eventual} gives this $O(d^{-2})$ bound with
$L=\pi$ for all sufficiently large $d$ and bounded $|X|$.
\end{corollary}
\begin{proof}
Let $Q$ be the nondecreasing quantile of $\mu$, and let $U$ be
uniform on $(0,1)$. Take the $d$ points
$Y_k=Q((k-1+U)/d)$ and randomly permute their coordinates.
Each coordinate then has law $\mu$.
For every $U$, the sum of the sampled values and $dm=d\int_0^1Q$
lie between the lower and upper Darboux sums.
Their difference is at most $Q(1-)-Q(0+)\le B$.
Thus $|\sum_kY_k-dm|\le B$ almost surely. This is the
classical bounded-support extreme-negative-dependence construction
\cite[Corollary~2.3(a)]{WangWangEND}, used here to control the
Fourier phase error. Combine with
Theorem~\ref{thm:frequency-residual} and the established phase window.
\end{proof}

\paragraph{Why localization cannot be silently dropped.}
The factor $x^2$ in \eqref{eq:local-residual} is essential.
Consider the symmetric law
$F=\tfrac14(\delta_{-1}+\delta_1+
                    \delta_{-\sqrt2}+\delta_{\sqrt2})$.
Here $m=(1+\sqrt2)/2$, and
$\varphi_F(t)=\tfrac12(\cos t+\cos(\sqrt2\,t))$.
By irrational rotation, there exist even positive integers $k$
and odd integers $l$ with $k\sqrt2-l\to0$.
At $t=2\pi k$, $\varphi_F(t)\to1$ while for odd $d$,
$\cos(dm t)=\cos(d\pi(k+k\sqrt2))\to-1$.
Thus $\kappa_d(F)=2$ for odd $d$, whereas
$K_d(F)\le C_d<2$ by the universal theorem of \cite{MartinevskiProfile}.
In particular $\kappa_d(F)-K_d(F)\ge 2-C_d\asymp d^{-1}$
for odd $d$. Bounded support alone therefore does not imply an
unrestricted $O(d^{-2})$ gap: localization of the scalar maximum is
a genuine hypothesis rather than a dispensable technicality.

\paragraph{A simple stratified Gaussian comparison bound.}
For a half-normal $\mu$ with quantile $Q$ and finite variance,
independently sample one uniform point in each quantile cell
$I_k=((k-1)/d,k/d)$, then randomly permute coordinates.
The sum has mean $dm$ and variance
\begin{equation}\label{eq:gaussian-stratified-V}
 V_d=\sum_{k=1}^d\left(
 d\int_{I_k}Q(u)^2\,du
 -\left[d\int_{I_k}Q(u)\,du\right]^2\right).
\end{equation}
This is a finite analytic integral, not a decimal estimate; it proves
$J_{d,2}(\mu)^2\le V_d$.
When the Gaussian global phase bound has been established (for example,
by Theorem~\ref{thm:models}), \eqref{eq:conditional-quadratic-gap}
therefore gives the explicit conditional upper gap
$\kappa_d-K_d\le x_d^2V_d/(2d^2m^2)$.
The strictly positive complementary lower gap is established by
transport methods in the companion P17. No claim of a sharp Gaussian
exponential rate is made here.

\paragraph{A sharper Gaussian bound from an attained convex-order minimum.}
The preceding cellwise construction is retained as an elementary,
self-contained benchmark. Its variance $V_d$ is a valid but generally
nonminimal upper bound for the residual. For the half-normal marginal
$\mu$ and every $d\ge3$, the classical homogeneous risk-aggregation
theorem of Bernard--Jiang--Wang
\cite[Theorem~3.2 and Proposition~3.4(iii)]{BernardJiangWang2014}
identifies an \emph{attainable} convex-order-minimal sum.
To make the improvement explicit, let $Q=F_\mu^{-1}$,
$0\le u\le1/d$, and set
\[
 H_d(u)=(d-1)Q((d-1)u)+Q(1-u),\qquad
 D_d(c)=\frac{d}{1-dc}\int_c^{1/d}H_d(u)\,du
 \quad (0\le c<1/d).
\]
Define the crossing parameter in the normalization used here by
\[
 c_d=\inf\bigl\{c\in(0,1/d):H_d(c)\le D_d(c)\bigr\},
\]
as in \cite[Equation~(3.14)]{BernardJiangWang2014}, and set
$T_{c_d}=H_d(U/d)$ on $\{U\le d c_d\}$ and
$T_{c_d}=D_d(c_d)$ otherwise, for $U\sim\operatorname{Unif}[0,1]$.
The cited theorem supplies an actual coupling with this aggregate
and shows that it is smaller than every admissible sum in convex
order. Since every aggregate has mean $dm$, minimizing its second
centered moment gives the \emph{exact} residual identity
\begin{equation}\label{eq:BJW-optimal-variance}
 J_{d,2}(\mu)^2=V_d^{\mathrm{BJW}}
 :=d\int_0^{c_d}\!\bigl(H_d(u)-dm\bigr)^2\,du
 +(1-dc_d)\bigl(D_d(c_d)-dm\bigr)^2
 \le V_d.
\end{equation}
Combined with the Gaussian global phase localization already
proved in Theorem~\ref{thm:models}, this yields for every $d\ge3$
\begin{equation}\label{eq:BJW-gaussian-phase-gap}
 0<\kappa_d(F)-K_d(F)
 \le\frac{x_d^2}{2d^2m^2}V_d^{\mathrm{BJW}},
 \qquad x_d\in[0,\pi]
 \text{ a maximizer of }G_d.
\end{equation}
The sharp aggregate and its construction belong to
\cite{BernardJiangWang2014}; the new step here is applying its
quadratic residual to the Fourier defect. Formula
\eqref{eq:BJW-gaussian-phase-gap} is an explicit analytic bound,
not a claim about the exact Gaussian value $K_d$ or an independently
proved sharp asymptotic decay rate.

\begin{theorem}[Median-stratified lower bound]\label{thm:median}
Let $F$ be nondegenerate, with finite mean $\mu$ and finite positive variance $\sigma^2$, and let $a$ be any median of $F$. Put $M=\E|X-a|>0$. Then, as $d\to\infty$,
\begin{equation}\label{eq:median}
K_d(F)\ge 2-\frac{\pi^2\sigma^2}{2M^2d}+o(d^{-1}).
\end{equation}
No density, unimodality, or symmetry is required.
\end{theorem}
\begin{proof}
Let $Q\in L^2(0,1)$ be a quantile function. Define $\mu_-=2\int_0^{1/2}Q(u)\dd u$, $\mu_+=2\int_{1/2}^1Q(u)\dd u$. Then $\mu=(\mu_-+\mu_+)/2$ and, by the median property,
\[
M=\int_{1/2}^1Q(u)\dd u-\int_0^{1/2}Q(u)\dd u,
\qquad \mu_{\pm}=\mu\pm M.
\]
Conditional on a fair random choice $B\in\{-,+\}$, partition the corresponding quantile half-interval into $d$ equal cells, sample a uniform point independently in each cell, evaluate $Q$ and randomly permute the $d$ resulting values. Every coordinate, conditional on $B$, has exactly the correct lower or upper half-quantile distribution; averaging over $B$ gives marginal $F$.

Write $S_d$ for the coordinate sum. Conditional on $B$, $\E(S_d\mid B)=d\mu_B$. If $Q_{d,B}$ denotes the cellwise conditional mean of $Q$ on that half, independence before random permutation gives
\[
\operatorname{Var}(S_d\mid B)
=d\int |Q(u)-Q_{d,B}(u)|^2\dd\mathsf U_B(u)=o(d),
\]
because piecewise-constant cell averages converge in $L^2$ to $Q$; $\mathsf U_B$ is uniform measure on the half-interval. Take $t_d=\pi/(dM)$. Since $e^{it_dd\mu_\pm}=-e^{it_dd\mu}$ and $|e^{iz}-1-iz|\le z^2/2$,
\[
\E e^{it_dS_d}=-e^{it_dd\mu}\bigl(1+o(d^{-1})\bigr).
\]
On the other hand, with $\varphi_F(t)=e^{i\mu t}(1-\sigma^2t^2/2+o(t^2))$,
\[
\varphi_F(t_d)^d=e^{it_dd\mu}\left(1-\frac{\pi^2\sigma^2}{2M^2d}+o(d^{-1})\right).
\]
The difference between these two characteristic functions at the frequency vector $(t_d,\ldots,t_d)$ proves \eqref{eq:median}.
\end{proof}

\begin{corollary}[First-order fixed-marginal asymptotics]\label{cor:asymptotic}
Suppose in addition to the assumptions of Theorem~\ref{thm:median} that $F$ is symmetric and satisfies (A1)--(A3). Then $M=m$ and
\begin{equation}\label{eq:asymptotic}
\boxed{\ K_d(F)=2-\frac{\pi^2\operatorname{Var}(X)}{2m^2d}+o(d^{-1}).\ }
\end{equation}
\end{corollary}
\begin{proof}
Theorem~\ref{thm:eventual} bounds $K_d(F)$ above by $\kappa_d(F)$. For bounded $x$, $\log\varphi(x/(dm))=-\sigma^2x^2/(2d^2m^2)+o(d^{-2})$. All maximizing $x_d$ converge to $\pi$. Evaluating at $\pi$ gives the required lower expansion of $\kappa_d(F)$, while $G_d(x_d)\le2-\sigma^2x_d^2/(2m^2d)+o(d^{-1})$ gives the same upper expansion. Thus $\kappa_d(F)=2-\pi^2\sigma^2/(2m^2d)+o(d^{-1})$. This sandwich avoids an unjustified rate conclusion from $x_d\to\pi$ alone. The lower bound \eqref{eq:median} coincides at first order.
\end{proof}

\begin{corollary}[First price relative to the universal optimum]\label{cor:price}
Under the assumptions of Corollary~\ref{cor:asymptotic},
\[
 C_d-K_d(F)=\frac{\pi^2}{2d}
 \left(\frac{\operatorname{Var}(X)}{(\E|X|)^2}-1\right)+o(d^{-1}),
\]
where $C_d$ is the unrestricted sharp constant from \eqref{eq:universal-cited} and \cite{MartinevskiProfile}.
\end{corollary}
\begin{proof}
Subtract \eqref{eq:asymptotic} from
$C_d=2-\pi^2/(2d)+O(d^{-2})$ from \cite{MartinevskiProfile}. Since $F$ is symmetric,
$\operatorname{Var}(X)=\E X^2\ge(\E|X|)^2$.
The coefficient is therefore nonnegative.
\end{proof}

The first order describes the true optimum even when exact mixability
fails. Higher-order moment information, in contrast, initially controls
only the scalar profile. This distinction is essential for the next result.
\begin{theorem}[Cumulant hierarchy for relaxed profiles]\label{thm:cumulants}
Let $k\ge1$ and let $F,G$ be symmetric distributions satisfying (A1)--(A3), each with a finite $(2k+2)$nd absolute moment. Let $a_{2j}(F)=\operatorname{cum}_{2j}(F)/(\E_F|X|)^{2j}$ and similarly for $G$. Suppose $a_{2j}(F)=a_{2j}(G)$ for $1\le j<k$. Then
\begin{equation}\label{eq:compare}
\kappa_d(F)-\kappa_d(G)
=\frac{(-1)^k\pi^{2k}}{(2k)!d^{2k-1}}
\bigl(a_{2k}(F)-a_{2k}(G)\bigr)+O(d^{-2k}).
\end{equation}
If $F,G$ additionally have $d$-completely mixable absolute-value laws for all sufficiently large $d$, the same expansion holds with $\kappa$ replaced by the true $K$.
For $k=2$ (matching normalized variances), the first contrast enters at order $d^{-3}$ via the fourth cumulant.
\end{theorem}
\begin{proof}
In a neighborhood of $u=0$ the characteristic functions are positive, so their logarithms have the finite-order even-cumulant expansions. Uniformly for $0\le x\le\pi$,
\[
\log P_d^F(x)-\log P_d^G(x)=
\frac{(-1)^k x^{2k}}{(2k)!d^{2k-1}}
\bigl(a_{2k}(F)-a_{2k}(G)\bigr)+O(d^{-2k-1}).
\]
Here $P_d^F$ and $P_d^G$ denote the functions~\eqref{eq:profile} for the two laws, using their own $m$; all lower normalized cumulants coincide. Since both $P_d$ equal $1+O(d^{-1})$ uniformly on $[0,\pi]$, exponentiating yields
\[
P_d^F(x)-P_d^G(x)=
\frac{(-1)^k x^{2k}}{(2k)!d^{2k-1}}
\bigl(a_{2k}(F)-a_{2k}(G)\bigr)+O(d^{-2k})
\]
uniformly on $[0,\pi]$. For finite second moment, differentiation of the characteristic function is legitimate and
$\ph'(u)=-\sigma^2u+o(u)$ uniformly as $u\to0$. Consequently
$P_d'(x)=-a_2x/d+o(d^{-1})$ uniformly on bounded $x$.
At any maximizing point near $\pi$, the stationary equation is
$\sin x_d=-P_d'(x_d)=O(d^{-1})$. Thus $x_d=\pi+O(d^{-1})$
for both laws. This uses a derivative expansion proved from the
moments, not formal differentiation of an unspecified remainder. Evaluate the difference at the two maximizing points to squeeze $\kappa_d(F)-\kappa_d(G)$ between expressions with the same leading term, proving \eqref{eq:compare}. Transfer to $K$ follows from Theorem~\ref{thm:eventual} when complete mixability holds.
\end{proof}
\section{Comparison and a continuous change of marginal}
The universal constant bounds every marginal problem, but its equality
law is very rigid. The following short statement makes that distinction
visible without assumptions on symmetry or moments.
\begin{proposition}[Strictness below the universal profile]\label{prop:strict}
For every atomless Rajchman law $F$ and integer $d\ge3$,
\[
 K_d(F)<C_d.
\]
\end{proposition}
\begin{proof}
The universal theorem in \cite{MartinevskiProfile} gives
$K_d(F)\le C_d$ and $C_d>1$.
If equality held, Lemma~\ref{lem:attainment} would give an optimizing
coupling and a finite frequency vector. The equality theorem of \cite{MartinevskiProfile} implies that
each marginal phase is supported on two points.
A zero frequency gives a constant phase; a nonzero frequency maps a
real variable to a given point of the unit circle only on a countable
set. Neither possibility is compatible with a two-atom phase law
and an atomless real marginal.
\end{proof}

The next family isolates a continuous cost of spreading a two-point
marginal while keeping its first absolute moment fixed. It also shows
why unimodality is not a premise of the general theorem.
\begin{proposition}[Rademacher--uniform bridge]\label{prop:rho}
Let $\varepsilon$ be a fair sign, $U\sim\mathrm{Unif}[-1,1]$ independent, let $\sinc u=\sin u/u$ with $\sinc 0=1$, and set $X_\rho=\varepsilon+\rho U$, $0\le\rho\le1$. Then
\[
\varphi_\rho(t)=\cos t\,\sinc(\rho t),\quad
\E|X_\rho|=1,\quad |X_\rho|\sim\mathrm{Unif}[1-\rho,1+\rho].
\]
For every $d\ge2$, $|X_\rho|$ is $d$-completely mixable and
\[
K_d(F_\rho)\ge M_d(\rho):=
\max_{0\le x\le\pi}\left\{
\left[\cos\left(\frac xd\right)\sinc\left(\frac{\rho x}{d}\right)\right]^d-\cos x\right\}.
\]
For each $d\ge3$, $M_d(\rho)$ strictly decreases on $[0,1]$. For every fixed $0<\rho\le1$, $K_d(F_\rho)=M_d(\rho)$ for all sufficiently large $d$, and
\begin{equation}\label{eq:rhoasymp}
C_d-K_d(F_\rho)=\frac{\pi^2\rho^2}{6d}+O(d^{-2}),
\end{equation}
where $C_d$ is the universal Rademacher extremum of
\cite{MartinevskiProfile}. The identity at $\rho=0$ is exactly the
unrestricted sharp-constant theorem of that reference.
\end{proposition}
\begin{proof}
The characteristic function follows by independence; $\rho\le1$ keeps $\varepsilon+\rho U$ in two disjoint signed intervals, so its modulus is the displayed uniform law. The pair/triple construction in the proof of Theorem~\ref{thm:models} shows that a uniform law is $d$-completely mixable for every $d\ge2$; affine transformations preserve this property. The common-sign construction from the proof of Theorem~\ref{thm:eventual} gives the lower bound.

For $d\ge3$, $\cos(x/d)>0$ for $0<x\le\pi$ and $\sinc(\rho x/d)$ is positive and strictly decreasing in $\rho$ there. The maximum of the expression for any larger $\rho$ occurs at positive $x$ (its value at $\pi$ is greater than $1$); evaluating the smaller-$\rho$ profile at that maximizing point gives strict monotonicity. If $0<\rho\le1$, the law has a bounded density, finite variance, and is symmetric, so Corollary~\ref{cor:bounded}, complete mixability, and profile localization show eventual equality with $M_d$.

Finally, $\operatorname{Var}(X_\rho)=1+\rho^2/3$. For these bounded laws, $\log\ph(u)=-(1+\rho^2/3)u^2/2+O(u^4)$, with its differentiated expansion. The stationary equation gives $x_d=\pi+O(d^{-1})$ and hence
$K_d(F_\rho)=2-\pi^2(1+\rho^2/3)/(2d)+O(d^{-2})$.
The constants may depend on a fixed $\rho>0$; no uniform sufficient
dimension as $\rho\downarrow0$ is asserted. For $\rho=0$, the unrestricted sharp-constant theorem
\cite{MartinevskiProfile} gives $C_d=M_d(0)$. Subtracting yields \eqref{eq:rhoasymp}.
\end{proof}

The strict monotonicity in this proposition is a statement about $M_d$.
It is not a theorem of finite-dimensional monotonicity of the full
$K_d(F_\rho)$ for all $d$ and $\rho$.
\section{Scope and remaining questions}
The common mechanism is a phase upper bound whose equality conditions
force a constant sum of moduli. Uniform marginals realize it in every
$d\ge3$; Gaussian marginals never do in finite dimension; compact spline
marginals exhibit exact support--mean thresholds. The median construction
shows that this failure of exactness need not change the first asymptotic
order. Higher cumulants compare the relaxed profiles, and compare the
true extrema only when their equality hypotheses hold.

Several boundaries remain. The general theorem gives no optimal least
dimension. The exact finite-dimensional Gaussian value is not determined
by its strict separation from $\kappa_d$. General nonsymmetric marginals,
unequal marginal laws and marginal distributions without the stated
spectral or anti-concentration hypotheses require other arguments.
A finite-support law, for example, can have arbitrarily remote Fourier
values near one and does not satisfy our spectral-gap premise.

Quantitative distance from a nonmixable law to the mixable class,
multifrequency dependence synthesis, and arithmetic constraints on
spectral selectors are natural related problems. They involve distinct
objectives or classes of marginals and are not included in the theorems
of this paper. The phase-contact principle gives a useful point of
comparison, not an automatic solution to those problems.
\appendix
\section{A three-factor estimate for remote frequencies}\label{app:threefactor}
The unrestricted universal bound, equality cases and asymptotic constant
are proved in \cite{MartinevskiProfile} and are not repeated here.
The following separate estimate retains its own proof because it concerns
a \emph{specified} marginal Fourier modulus in the three-factor case,
which is needed for the uniform side-lobe analysis below.

\begin{lemma}[One marginal in a three-factor product]\label{lem:H}
If $|Z_j|=1$ and $|\E Z_1|=r$, then
\[
 |\Delta(Z_1,Z_2,Z_3)|\le
 H(r):=\frac{r+\sqrt{4-3r^2}}2\le1+\frac r2.
\]
\end{lemma}
\begin{proof}
Put $W=Z_2Z_3$, $u=|\E W|$, $z=\E Z_2\E Z_3$ and
$q=|\E W-z|$. Cauchy--Schwarz and
$\sqrt{(1-a^2)(1-b^2)}\le1-ab$ show $|z|+q\le1$.
Since $q\le u+|z|$, it follows that $q\le(1+u)/2$.
Splitting off $Z_1$ now gives
\[
 |\Delta|\le\sqrt{1-r^2}\sqrt{1-u^2}+\frac r2(1+u)
 \le\frac r2+\sqrt{1-r^2+\frac{r^2}{4}}.
\]
The last step is Cauchy--Schwarz in $\R^2$.
\end{proof}
\section{The uniform law: the central lobe and its two exceptional dimensions}\label{app:uniform}
The first-lobe estimate follows the common phase test. Only dimensions
three and four need additional work: a single remote sinc lobe is then
not small enough for the trivial product bound. A distance to the even
or odd phase lattice measures the cost of bringing that coordinate
back to an extremal phase. Its one-dimensional calculus replaces any
subdivision of a frequency box.

The following rough contact bounds will also be used in the next two
appendices:
\begin{equation}\label{eq:contact-bounds}
 \frac{58}{25}<a<\frac73,\qquad
 \frac{21}{29}<\eta<\frac8{11},\qquad
 \sqrt5<a<\frac{3\pi}{4},\quad \eta<\frac34.
\end{equation}
For an explicit verification, put $z=a/2$ in $\sin z-2z\cos z$.
The alternating Taylor bounds through degrees nine and eight give
opposite signs at $a=58/25$ and $a=7/3$; monotonicity from
Lemma~\ref{lem:contact} locates the contact. The bounds for $\eta$
follow from $\eta=2a/(1+a^2)$. These are deliberately rough
estimates of an already defined contact, not additional model parameters.
We use the classical bounds $223/71<\pi<22/7$ when clearing the
few rational signs below. Each comparison below follows from the stated Taylor inequalities and these bounds for $\pi$.

\begin{lemma}[The first remote sinc lobe]\label{lem:sidelobe}
For $t\ge\pi$, $|\sinc t|<2/9$.
\end{lemma}
\begin{proof}
The maximum in the first negative lobe occurs at the unique
$\vartheta\in(\pi,3\pi/2)$ satisfying $\tan\vartheta=\vartheta$,
and equals $(1+\vartheta^2)^{-1/2}$. Since
$\tan(7\pi/5)=\sqrt{5+2\sqrt5}<7\pi/5$,
$\vartheta>7\pi/5>\sqrt{77}/2$, so this value is below $2/9$.
Later lobes are bounded by $1/(2\pi)$, smaller than the value
$2/(3\pi)$ already attained in the first negative lobe.
\end{proof}

Let $F=U[-1,1]$, so $m=1/2$, $\ph(t)=\sinc t$, $\gamma=1/4$, and $P_d(x)=\sinc(2x/d)^d$.
\begin{lemma}[Entire uniform central window]\label{lem:uniformW}
With $\Delta=\E e^{i\sum_jt_jX_j}-\prod_j\ph(t_j)$, the phase-window bound $K_{\rm first\ lobe}\le\kappa_d(F)$ holds for every $d\ge3$.
\end{lemma}
\begin{proof}
Here $b=\pi/4$. As $\sqrt5<a<3\pi/4$, we have $1/\sqrt2<\eta<\sqrt5/3<3/4$. The small-$x$ test in Lemma~\ref{lem:window} follows from
\[
 \eta b+\eta^2\pi^2/16<3\pi/16+9\pi^2/256<1.
\]
On $[a,\pi]$, let $Q(x)=\sin x/(4xP_3(x))$. Logarithmic differentiation yields
\[
(\log Q)'=\cot x+2/x-2\cot(2x/3),\qquad
(\log Q)''=-\csc^2x-2/x^2+(4/3)\csc^2(2x/3)<0.
\]
The latter inequality follows from $\sin x\le \eta<3/4$ and $2x/3\in[\pi/3,2\pi/3]$. At the natural contact $(\log Q)'(a)=(5-a^2)/(2a)-2\cot(2a/3)<0$ because $a>\sqrt5$ and $2a/3<\pi/2$. Hence $Q$ decreases. Since $P_3(a)\ge(2/\pi)^3$ and $\eta/a=2/(1+a^2)$,
\[
Q(a)\le\frac{\pi^3}{16(1+a^2)}<\frac4{\pi^2},
\]
where the last inequality follows from $\pi^5<64(1+a^2)$, $a^2>5$, $\pi<22/7$.

For $b\le x\le a$, $xP_3(x)$ is log-concave and has its minimum at an endpoint. At $b$, $bP_3(b)=27/(4\pi^2)>\eta\pi^2/16$; at $a$ the preceding outer-contact inequality gives $aP_3(a)>\eta\pi^2/16$. Furthermore, the characteristic-function representation of the independent normalized sum gives
$|P'_d(x)|\le2/\sqrt{3d}\le2/3<\eta$.
First-lobe log-concavity implies $P_d(x)\ge P_3(x)$ for $d\ge3$. All four conditions of Lemma~\ref{lem:window} follow.
\end{proof}

\begin{lemma}[Sharp phase-lattice stability]\label{lem:lattice}
Let $U\sim U[-1,1]$ and let $\Lambda$ be the even lattice $2\pi\mathbb Z$ or the odd lattice $\pi(2\mathbb Z+1)$. For $t>0$ put
\[
\rho_{t,\Lambda}(\psi)=\E\operatorname{dist}(tU-\psi,\Lambda).
\]
Then $\rho_{t,\Lambda}(\psi)\ge\rho_{t,\Lambda}(0)-\psi^2/(2t)$. Moreover,
\[
\begin{aligned}
\rho_{t,2\pi\mathbb Z}(0)&=\frac\pi2+\frac{(t-\pi)(2\pi-t)}{2t}\ge\frac\pi2+|\sinc t|,&&\pi\le t\le2\pi,\\
\rho_{t,\pi(2\mathbb Z+1)}(0)&=\frac\pi2+\frac{(t-2\pi)(3\pi-t)}{2t}\ge\frac\pi2,&&2\pi\le t\le3\pi.
\end{aligned}
\]
\end{lemma}
\begin{proof}
The distance function $g(u)=\operatorname{dist}(u,\Lambda)$ is even and one-Lipschitz. Averaging it over the interval $[-t-\psi,t-\psi]$ yields
$\rho'_{t,\Lambda}(\psi)=[g(t+\psi)-g(t-\psi)]/(2t)$ almost everywhere, so $\rho'\ge-\psi/t$ for $\psi\ge0$ and integration proves the phase-stability inequality. The exact expressions at $\psi=0$ are integrals of the triangular-wave distance function. For the extra bound on the first negative lobe, put $u=t-\pi$. The function $u(\pi-u)/2-\sin u$ is concave on $[0,\pi]$ and vanishes at both endpoints; hence $\sin u\le u(\pi-u)/2$, which gives $(t-\pi)(2\pi-t)/2\ge|\sin t|$.
\end{proof}

\begin{lemma}[One exterior uniform coordinate]\label{lem:directional}
Let $d=3$, $t=t_1\ge\pi$, $0\le t_2,t_3<\pi$, $\beta=(t_2+t_3)/2$, $z=|\sinc t|$, $r=\sinc t_2\sinc t_3$, $Q=zr$. Use the even lattice when $\sinc t<0$, and the odd lattice when $\sinc t>0$. Put $A=(\rho_{t,\Lambda}(0)-\beta)_+$. Then any coupling satisfies
\[
|\Delta|\le\max\left\{1,\ 1+Q-\frac2{\pi^2}\left[A^2-(A-2Qt)_+^2\right]\right\}.
\]
\end{lemma}
\begin{proof}
For $Y=t_2X_2+t_3X_3$, $\E|Y|\le\beta$. The triangle inequality for distance to $\Lambda$ yields
$\E\operatorname{dist}(tX_1+Y-\psi,\Lambda)\ge\rho_{t,\Lambda}(\psi)-\beta$. The lattice version of the cosine inequality is
$1\mp\cos u\ge 2\operatorname{dist}(u,\Lambda)^2/\pi^2$ with the sign selected by the lattice. Jensen's inequality and the complex directional dual bound give
\[
|\Delta|\le\max_{|\psi|\le\pi}\left\{1+Q\cos\psi-
\frac2{\pi^2}(\rho_{t,\Lambda}(\psi)-\beta)_+^2\right\}.
\]
For $|\psi|\ge\pi/2$ the expression is at most $1$. Otherwise, using $1-\cos\psi\ge4\psi^2/\pi^2$ and Lemma~\ref{lem:lattice}, it is bounded by
$1+Q-\frac2{\pi^2}[(A-v/(2t))_+^2+2Qv]$, where $v=\psi^2$. Minimizing over all $v\ge0$ gives
$\inf[(A-v/(2t))_+^2+2Qv]=A^2-(A-2Qt)_+^2$, as follows by differentiation on $v\in[0,2tA]$ and checking the endpoints.
\end{proof}

\begin{lemma}[Uniform $d=3$ exterior frequencies]\label{lem:uniform3tail}
Every frequency vector with a coordinate outside the first sinc lobe satisfies $|\Delta|<\kappa_3(F)$.
\end{lemma}
\begin{proof}
The test phase $x=3$ gives
\[
\kappa_3(F)\ge\sinc(2)^3-\cos3>(909/2000)^3+97/98>1+\tau,
\qquad\tau=1/12.
\]
The nonsharp height margin $\tau$ is obtained at the displayed trial phase; the strict bounds follow from alternating sine series and $\pi-3<1/7$. If two coordinates satisfy $|t_j|\ge\pi$, then $|p|\le(2/9)^2<\tau$. If one satisfies $|t|\ge3\pi$, Lemma~\ref{lem:H} and $|\sinc t|\le1/(3\pi)$ give $|\Delta|\le H(|\sinc t|)\le1+1/(6\pi)<1+\tau$. It remains to consider a unique exterior coordinate $t\in[\pi,3\pi]$. We may take the two remaining frequencies nonnegative.

Put $R(\beta)=\sinc^2\beta$ and $z_0=2/9$. By log-concavity of the first lobe, $r\le R(\beta)$. If $Q=zr\le\tau$ the trivial bound suffices.

On the negative lobe $\pi\le t\le2\pi$, Lemmas~\ref{lem:lattice} and \ref{lem:directional} reduce the required inequality to
\[
\Psi_-(z,\beta)=\tau+\frac2{\pi^2}L_{\pi/6}(\pi/2+z-\beta)-zR(\beta)>0,
\quad L_h(v)=v_+^2-(v_+-h)_+^2.
\]
Indeed $2Qt>2\pi\tau=\pi/6$. Since $L_h'\le2h$, $\partial_z\Psi_-\le2/(3\pi)-R(\beta)<0$ when $zr>\tau$ (then $R(\beta)>3/8$); thus it suffices to use $z=z_0$. Set $\beta_0=\pi/3+2/9$ and $\beta_1=\pi/2+2/9$. For $0\le\beta\le\beta_0$, $L_h$ is affine, and $|R'|\le2\beta/3$ yields $\Psi_-'\le-2/(3\pi)+4\beta/27<0$. For $\beta_0\le\beta\le\beta_1$, $L_h(v)=v^2$ and
\[
\Psi_-''=4/\pi^2-(2/9)R''\ge4/\pi^2-4/27>1/4,
\]
using $|R''|\le\E(U_1+U_2)^2=2/3$. At the natural phase $\beta=\pi/2$,
\[
\Psi_-(\pi/2)=\frac1{12}-\frac{64}{81\pi^2},\qquad
\Psi_-'(\pi/2)=\frac{8(4-\pi)}{9\pi^3}.
\]
A quadratic support inequality gives
$\Psi_-\ge\Psi_-(\pi/2)-2\Psi_-'(\pi/2)^2>0$ throughout the middle interval (the last comparison follows by multiplying positive powers of $\pi$ and using $223/71<\pi<22/7$). For $\beta\ge\beta_1$, $L_h=0$ and
$\Psi_-\ge\tau-z_0/\beta_1^2>0$, since $\beta_1>\sqrt{8/3}$. Thus the negative lobe is closed.

On the positive lobe $2\pi\le t\le3\pi$, $z\le1/(2\pi)$, $2Qt>\pi/3$, and the odd lattice cost is at least $\pi/2$. It is essential here to retain the \emph{truncated} square-difference $L_h$: replacing it by the full square when its argument exceeds $h$ would be incorrect. Write $A=(\pi/2-\beta)_+$ and $h=\pi/3$. The directional lemma yields
\[
 |\Delta|\le 1+zr-\frac2{\pi^2}L_h(A)
 \le1+\frac{R(\beta)}{2\pi}-\frac2{\pi^2}L_h(A).
\]
If $0\le\beta\le\pi/6$, then $A\ge h$, hence $L_h(A)\ge h^2$ and, using $R(\beta)\le1$,
\[
 |\Delta|\le1+\frac1{2\pi}-\frac29<1<\kappa_3(F).
\]
If $\beta\ge\pi/6$, then $A\le h$ and $L_h(A)=A^2$. The remaining sufficient inequality is therefore
\[
\Psi_+(\beta)=\tau+\frac2{\pi^2}(\pi/2-\beta)_+^2-\frac{R(\beta)}{2\pi}>0.
\]
For $\beta\ge\pi/2$, this follows from $R(\beta)\le\beta^{-2}$ and $\tau>2/\pi^3$. For $\pi/6\le\beta\le\pi/2$,
$\Psi_+''\ge4/\pi^2-1/(3\pi)>1/4$, and
\[
\Psi_+(\pi/2)=\frac1{12}-\frac2{\pi^3},\qquad
\Psi_+'(\pi/2)=\frac8{\pi^4}.
\]
Therefore $\Psi_+>1/12-2/\pi^3-128/\pi^8>0$, by elementary strict inequalities for $\pi$. This closes the positive lobe without a nonvalid quadratic extension.
\end{proof}

\begin{lemma}[Uniform $d=4$ exterior frequencies]\label{lem:uniform4tail}
Every frequency vector with a coordinate outside the first lobe has defect less than $\kappa_4(F)$.
\end{lemma}
\begin{proof}
The test $x=3$ gives $\kappa_4(F)>1+9/50$ using
$\sinc(3/2)>83/125$ and $-\cos3>97/98$. Two exterior coordinates give $|p|\le(2/9)^2<9/50$. Suppose one coordinate is exterior, and let $\beta=\tfrac12(t_2+t_3+t_4)$, $r=\prod_{j=2}^4\sinc t_j$. When $\beta\ge\pi/3$, log-concavity gives
$|p|\le(2/9)\sinc(2\beta/3)^3\le(2/9)\sinc(2\pi/9)^3<9/50$.
For $\beta\le\pi/3$, put $Y=\sum_{j=2}^4t_jX_j$, so $|Y|\le2\beta<\pi$ and $\E|Y|\le\beta$. Decomposing
$\Delta=\E[e^{it_1X_1}(e^{iY}-1)]+\ph(t_1)(1-r)$, using concavity of $2\sin(u/2)$ on $[0,\pi]$ and $1-r\le(2\beta)^2/6$, yields
\[
|\Delta|\le2\sin(\beta/2)+(2/9)(2\beta^2/3)
\le1+\frac{4\pi^2}{243}<1+9/50.
\]
\end{proof}

\subsection*{Assembly for every dimension}
The central bound is Lemma~\ref{lem:uniformW}. For $d=3,4$ the
remote frequencies are controlled by the preceding two lemmas.
For $d\ge5$, perspective monotonicity of the concave $\log\sinc$
gives $P_d(\pi)\ge P_5(\pi)$, and
\[
 P_5(\pi)=\sinc(2\pi/5)^5>(133/176)^5>2/9.
\]
Indeed $\sin(2\pi/5)=\sqrt{(5+\sqrt5)/8}>19/20$ and
$2\pi/5<44/35$. Thus a remote coordinate gives
$|\Delta|\le1+2/9<1+P_d(\pi)$.
For frequencies in the first positive lobe but $x>\pi$, the
product is bounded by $P_d(x)\le P_d(\pi)$.
The profile itself has its global maximum in $[0,\pi]$:
beyond the first lobe its $d$th marginal power is at most $(2/9)^d$,
whereas $P_d(\pi)\ge P_3(\pi)>(2/9)^3$ and increases in $d$.
The finite phase test confines maximizing contacts above $a$, and
$P_d'(\pi)<0$ confines them below $\pi$.
This proves all analytic assertions needed for the uniform part of
Theorem~\ref{thm:models}.
\section{Gaussian marginals: exact shift cost and strict non-attainment}\label{app:gaussian}
The quadratic density bound alone is slightly too weak here. We retain
the exact Gaussian stop-loss curvature, which makes the normalized
phase cost monotone in the shift. This reduces all nonzero shifts to
one endpoint comparison. There are no remote spectral lobes.
Let $F=N(0,1)$. Then $m=\sqrt{2/\pi}$, $\gamma=m f(0)=1/\pi$, and
\[
 P_d(x)=\exp(-\pi x^2/(4d)),\qquad d\ge3.
\]

\begin{lemma}[Exact Gaussian stop-loss curvature]\label{lem:gaush}
For $x>0$ the stop-loss cost has
\[
 h''_x(\beta)=\frac2{\pi x}\exp\left(-\frac{\beta^2}{\pi x^2}\right),\quad
 h_x(0)=h'_x(0)=0.
\]
Write $b=\sqrt\pi/2$. For $x\ge b$, $h_x(\beta)/(1-\cos\beta)$ is nondecreasing on $0<\beta\le\pi/2$.
\end{lemma}
\begin{proof}
Differentiate the stop-loss identity in Lemma~\ref{lem:order} and use the Gaussian density at $\beta/T$ with $T=x/m$. Integrating twice and scaling gives
\[
 \frac{h_x(\beta)}{\beta^2}
 =\frac2{\pi x}\int_0^1(1-v)\exp\left(-\frac{\beta^2v^2}{\pi x^2}\right)\,dv.
\]
The normalized weight $(1-v)e^{-cv^2}$ has second moment at most $1/6$: its derivative with respect to $c$ is minus the variance of $v^2$, and the value at $c=0$ is $1/6$. Therefore
\[
 \frac d{d\beta}\log\frac{h_x(\beta)}{\beta^2}\ge-\frac\beta{3\pi x^2}.
\]
On the other hand, the cotangent partial-fraction expansion \cite[Section~4.22]{DLMF} gives
$\frac d{d\beta}\log((1-\cos\beta)/\beta^2)
=\cot(\beta/2)-2/\beta\le-\beta/6$.
As $\pi b^2=\pi^2/4>2$, the derivative of the logarithm of the claimed ratio is positive.
\end{proof}

\begin{lemma}[Exact Gaussian phase contact]\label{lem:gaussW}
For all $d\ge3$, every frequency vector satisfies the global upper bound
$|\Delta|\le\kappa_d(F)$; all phase-window inequalities are strict at $\beta>0$ whenever an equality at height $\kappa_d(F)$ is possible.
\end{lemma}
\begin{proof}
There are no negative or external spectral lobes: $\ph(t)=e^{-t^2/2}$ is positive and its logarithm strictly concave for every $t$. Jensen gives $p\le P_d(x)$ for every frequency vector. Also $P_d$ strictly decreases in $x$, so when $x>\pi$,
$|\Delta|\le1+p\le1+P_d(\pi)<\kappa_d(F)$, as $P_d'(\pi)<0$.

For $0<x<b$, use $h_x(\beta)\le\beta$ and the chord inequality
$\cos\beta\le1-4\beta^2/\pi^2$ on $[0,\pi/2]$. The second
phase branch is at most
\[
 \eta x+\eta\beta-4\beta^2/\pi^2
 \le\eta b+\eta^2\pi^2/16
 <\frac{64}{99}+\frac{40}{121}=\frac{1064}{1089}<1.
\]
Here \eqref{eq:contact-bounds}, $b<8/9$ and $\pi^2<10$ were used.
This is an upper bound for the entire shift interval; no approximation
of the maximum of $\eta\beta+\cos\beta$ is needed.
For $x\ge b$ it suffices by Lemma~\ref{lem:gaush} to absorb the full shift at the endpoint $\beta=\pi/2$. The elementary Taylor bound $e^{-y}\le1-y+y^2/2$ yields
\[
 h_x(\pi/2)\le U(x):=\frac\pi{4x}
 \left(1-\frac\pi{24x^2}+\frac{\pi^2}{480x^4}\right).
\]
We claim
\begin{equation}\label{eq:gausscontact}
 \eta U(x)<P_3(x)\quad(b\le x\le a),\qquad
 \sin x\,U(x)<P_3(x)\quad(a\le x\le\pi).
\end{equation}
Put $f(x)=1-\pi/(24x^2)+\pi^2/(480x^4)$, so
$U(x)=\pi f(x)/(4x)$. Differentiating twice shows
\[
 (\log U)''>0\quad(x\ge b).
\]
For completeness, after clearing positive factors its numerator is the polynomial
\[
 46080v^4-15360v^3+2352v^2-48v+1
 =46080w^4+30720w^3+8112w^2+1128w+76>0,
 \quad v=x^2/\pi,\ w=v-1/4\ge0.
\]
Consequently $\log(U/P_3)$ is strictly convex on $[b,a]$, and its maximum occurs at an endpoint.
At $b$, $U(b)\le\pi/(4b)=b$ and $\eta<3/4$, so
\[
 \frac{\eta U(b)}{P_3(b)}<\frac34 b\,e^{\pi b^2/12}
 <\frac34\frac{24}{19}=\frac{18}{19}<1,
\]
using $b<1$, $\pi^2<10$ and $e^u\le1/(1-u)$ for $0\le u<1$.

At the natural contact $a$, $\eta=2a/(1+a^2)$ gives
\[
 \frac{\eta U(a)}{P_3(a)}=
 \frac{\pi e^{\pi a^2/12}}{2(1+a^2)}
 \left(1-\frac{\pi}{24a^2}+\frac{\pi^2}{480a^4}\right)<1.
\]
For clarity, this last endpoint needs only the following short Taylor
estimate. Since $a^2>5$ and $a<7/3$, the function
$e^{\pi y/12}/(1+y)$ is increasing for $y\ge5$, and
\[
 f(a)<1-\frac9{392}+\frac1{1200}.
\]
For $z=77/54$, Taylor's formula with its geometric remainder gives
\[
 e^z\le\sum_{j=0}^6\frac{z^j}{j!}
 +\frac{z^7}{7!(1-z/8)}<\frac{25}{6}.
\]
Consequently
\[
 \frac{\eta U(a)}{P_3(a)}
 <\frac{(22/7)(25/6)}{2(1+49/9)}
   \left(1-\frac9{392}+\frac1{1200}\right)<1.
\]
Both final comparisons are rational after substitution. Their role is
only to bound the value at the already defined cosine contact.

For $x\ge a$, $f'(x)>0$, $f''(x)<0$, hence $(\log U)''<1/x^2$. Therefore
\[
 \left[\log\frac{\sin x\,U(x)}{P_3(x)}\right]''
 <-\csc^2x+\frac1{x^2}+\frac\pi6
 \le-1+\frac1{a^2}+\frac\pi6<0.
\]
At $a$ its first derivative equals
\[
 \frac{a(\pi-3)}6-\frac1{2a}+\frac{f'(a)}{f(a)}<0,
\]
Indeed, $a^2>5$, $a>2$ give $f'(a)/f(a)<11/409<1/20$, while the first two terms are at most $1/18-3/14$. The outer contact ratio thus strictly decreases, and its value at $a$ is already below $1$.

Both bounds~\eqref{eq:gausscontact} follow, and remain valid with $P_d$ since $P_d\ge P_3$ for $d\ge3$. The absorbed expression $-1+\eta x+P_d(x)$ increases on $[b,a]$: indeed
$|P_d'|\le\sqrt{\pi/(2de)}\le\sqrt{\pi/(6e)}<\eta$.
For $a\le x\le\pi$ absorption gives $P_d(x)-\cos x$. This concludes the global bound.
\end{proof}

The absorbed envelope on $[b,a]$ increases, whereas for $x<b$ it is
below one. Thus no scalar maximizer lies below $a$; the strict derivative
at $a$ rules out $a$ itself. Since $P_d'(\pi)<0$, every maximum
lies in $(a,\pi)$. The preceding bound and the absence of remote
lobes prove the analytic hypotheses of
Lemma~\ref{lem:finite-equality}. The Gaussian conclusion of
Theorem~\ref{thm:models} follows from unbounded support of $|X|$.
\section{Spline marginals: the support--mean threshold}\label{app:splines}
The phase calculation is shared by the two laws. Their different
answers come only at the realization step, where the support endpoint
is compared with the total available mean.
Let $F_n$ be the law of the sum of $n$ independent $U[-1/2,1/2]$ variables. The cases $n=3$ and $n=4$ are, respectively, the \emph{quadratic} and \emph{cubic} B-spline densities; the degree is $n-1$, not $n$. Their parameters are
\[
 \begin{array}{c|ccc}
 n&m_n=\E|X|&\gamma_n=f_n(0)m_n&\lambda_n=(6m_n)^{-1}\\\hline
 3&13/32&39/128&16/39\\
 4&7/15&14/45&5/14
 \end{array},\qquad
 \ph_n(t)=\sinc(t/2)^n,
 \quad P_{d,n}(x)=\sinc\!\left(\frac{x}{2dm_n}\right)^{nd}.
\]

For this appendix set $P_d=P_{d,n}$ and
$\kappa_{d,n}=\kappa_d(F_n)$, with $n\in\{3,4\}$ fixed.
\begin{lemma}[The uniform B-spline phase inequalities]\label{lem:bsplineW}
For each $n\in\{3,4\}$ and every integer $d\ge3$, the central phase-window bound in Lemma~\ref{lem:window} holds strictly away from zero phase shift.
\end{lemma}
\begin{proof}
Set $\gamma=\gamma_n$, $m=m_n$, $\lambda=\lambda_n$ and $b=\pi\sqrt\gamma/2$. It suffices to prove the inequalities for the analytic profile at $d=3$: $P_d\ge P_3$ by strict log-concavity of $\sinc$ on its first positive lobe. The common contact bounds~\eqref{eq:contact-bounds} apply, and
$5/6<b<8/9$ follows directly from the displayed values of $\gamma_n$.
Consequently the small-budget condition
\[
 \eta b+\eta^2\pi^2/16<1
\]
follows from $\eta<8/11$, $b<8/9$, $\pi^2<10$: the resulting upper bound is $1064/1089<1$.

For the intermediate window $b\le x\le a$, $\log(xP_3(x))$ is strictly concave, so its minimum is at an endpoint. Because $b>5/6$ and the variance bound for $F_n$ gives $\ph_n(b/(3m))>9/10$, we have
\[
 bP_3(b)>\frac56\left(\frac9{10}\right)^3>\frac7{12}
 >\frac{\eta\gamma\pi^2}{4}.
\]
At $a$, the corresponding inequality follows from the stronger outer-contact bound proved next.

For the outer window define
\[
 R(x)=\frac{\gamma\sin x}{xP_3(x)},\qquad
 D(u)=\frac1u-\cot u=2u\sum_{k\ge1}\frac1{k^2\pi^2-u^2}.
\]
With $\lambda x= x/(6m)$, logarithmic differentiation gives
\[
 (\log R)'=\cot x-\frac1x+3n\lambda D(\lambda x),
 \quad (\log R)''=-\csc^2 x+\frac1{x^2}+3n\lambda^2D'(\lambda x).
\]
For $u^2\le2$, the elementary estimates obtained from the cotangent partial fractions and $\sin u\ge u-u^3/6$ imply
$D(u)\le u/[3(1-u^2/\pi^2)]$ and $D'(u)\le1$.
For the first inequality, bound each partial-fraction denominator by
$k^2\pi^2(1-u^2/\pi^2)$ and sum $\sum_{k\ge1}k^{-2}=\pi^2/6$.
For the second, $D'=1/\sin^2u-1/u^2$ and
$u-\sin u\le u^3/6$ imply
$D'\le[3(1-u^2/6)^2]^{-1}\le3/4$ when $u^2\le2$.
Since $\lambda\pi<\sqrt2$, $\sin x\le \eta<3/4$ for $x\in[a,\pi]$, $a^2>5$, and $3n\lambda^2\le75/49$, we have
\[
 (\log R)''<-\frac{16}{9}+\frac15+\frac{75}{49}<0.
\]
At the contact $a$ the first derivative is negative:
\[
 (\log R)'(a)\le-\frac{1+a^2}{2a}+
 \frac{n\lambda^2a}{1-\lambda^2a^2/\pi^2}<0.
\]
For example, bound its positive term above by
$ n\lambda^2(7/3)/(1-\lambda^2(7/3)^2/9)$ and the magnitude
of its negative term below by $[1+(58/25)^2]/[2(7/3)]$.
The latter is strictly larger for both displayed rational values of
$\lambda$. Thus $R$ decreases on $[a,\pi]$.

Finally at $a$ we have
\[
 R(a)=\frac{2\gamma}{(1+a^2)P_3(a)}<\frac{49}{121}<\frac4{\pi^2}.
\]
Indeed the alternating sine bound
$\sinc u\ge S_6(u):=1-u^2/6+u^4/120-u^6/5040$
for $0\le u\le\lambda(7/3)$ gives $P_3(a)\ge S_6(\lambda(7/3))^{3n}$, and the following \emph{exact rational} comparison proves the required inequality for $n=3,4$:
\[
 \frac{2\gamma_n}{[1+(58/25)^2]S_6((7/3)\lambda_n)^{3n}}<\frac{49}{121}.
\]
Multiplying by the displayed positive denominators verifies the strict inequality. The bound at $a$ also supplies the endpoint condition for the intermediate window.

Finally $|P'_d(x)|\le\sqrt{\mathrm{Var}(F_n)/(d m_n^2)}$
for every $x$, and for $d\ge3$ this is at most $\max(\sqrt{256/507},5/7)<21/29<\eta$.
All four conditions of Lemma~\ref{lem:window} now hold.
\end{proof}

\begin{lemma}[B-spline spectral side-lobes]\label{lem:bsplinetails}
For $n\in\{3,4\}$, $d\ge3$, a frequency vector with some $|t_j|\ge2\pi$ satisfies $|\Delta|<\kappa_{d,n}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:sidelobe}, one exterior marginal CF obeys
\[
 |\ph_n(t_j)|\le(2/9)^n\le(2/9)^3=:r_*.
\]
For $d=3$, the three-factor bound $H(r)\le1+r/2$ yields
$|\Delta|\le1+r_*/2$. For $d\ge4$, the elementary upper bound $|\Delta|\le1+r_*$ suffices. Both bounds are smaller than $\kappa_{d,n}$ because
\[
 \kappa_{d,n}\ge1+P_{d,n}(\pi)\ge1+P_{3,n}(\pi)
 >1+(19/27)^{12}>1+(2/9)^3.
\]
The bound $P_{3,n}(\pi)>(19/27)^{12}$ follows from $\lambda_n\pi<4/3$ and $\sinc u\ge1-u^2/6>19/27$; the inequality is strict in both cases.
\end{proof}

The first-lobe product is strictly decreasing; budgets above $\pi$
are bounded by $1+P_{d,n}(\pi)$. The outer scalar profile is likewise
smaller, since its marginal power is at most $(2/9)^{nd}$ there.
The strict central bounds and the endpoint derivative confine all
maximizing contacts to $(a,\pi)$.

For completeness, the densities needed for the realization step are
\[
 f_3(x)=\begin{cases}3/4-x^2,&|x|\le1/2,\\
 (3/2-|x|)^2/2,&1/2\le|x|\le3/2,\\0,&\text{otherwise},\end{cases}
\]
and
\[
 f_4(x)=\begin{cases}2/3-x^2+|x|^3/2,&|x|\le1,\\
 (2-|x|)^3/6,&1\le|x|\le2,\\0,&\text{otherwise}.\end{cases}
\]
They follow by convolving uniform densities, are symmetric and
nonincreasing on the positive half-line, and direct polynomial
integration gives the displayed $m_n$ and $f_n(0)$.
Thus the density of $|X_n|$ is decreasing on its full essential support.
This verifies every premise of the monotone-density theorem used in
Theorem~\ref{thm:models}. No assertion about complete mixability of
$X_n$ itself is substituted for complete mixability of its modulus.
\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.


\begin{thebibliography}{10}
\bibitem{MartinevskiProfile}
A.~Martinevski,
\emph{A sharp universal profile for multivariate
characteristic-function factorization},
companion preprint, text revision of 13 October 2026.
An earlier version appeared at
\url{https://doi.org/10.5281/zenodo.23021780}. \href{https://doi.org/10.5281/zenodo.23355587}{doi:10.5281/zenodo.23355587}.
\bibitem{Daniusis} P.~Daniu\v{s}is, S.~Juneja, L.~Kuzma and V.~Marcinkevi\v{c}ius,
\emph{Measuring Statistical Dependence via Characteristic Function IPM},
\emph{Entropy} \textbf{27} (2025), 1254,
\url{https://doi.org/10.3390/e27121254}.
\bibitem{WangWang} B.~Wang and R.~Wang,
\emph{The complete mixability and convex minimization problems with monotone marginal densities},
J. Multivariate Anal. \textbf{102} (2011), 1344--1360,
Theorem~2.4, \url{https://doi.org/10.1016/j.jmva.2011.05.002}.
\bibitem{BernardJiangWang2014}
C.~Bernard, X.~Jiang and R.~Wang,
\emph{Risk aggregation with dependence uncertainty},
Insurance Math. Econom. \textbf{54} (2014), 93--108,
doi:10.1016/j.insmatheco.2013.11.005.

\bibitem{WangWangEND} B.~Wang and R.~Wang,
\emph{Extreme negative dependence and risk aggregation},
J. Multivariate Anal. \textbf{136} (2015), 12--25,
\url{https://doi.org/10.1016/j.jmva.2015.01.006}.
\bibitem{WangSurvey} R.~Wang, \emph{Current open questions in complete mixability},
Probability Surveys \textbf{12} (2015), 13--32, Section~2.2(b),
\url{https://doi.org/10.1214/14-PS250}; text version
\url{https://arxiv.org/html/1411.6190}.
\bibitem{KoikeLinWang} T.~Koike, L.~Lin and R.~Wang,
\emph{Joint mixability and notions of negative dependence},
Math. Oper. Res. \textbf{49} (2024), 2786--2802,
\url{https://doi.org/10.1287/moor.2022.0121}.
\bibitem{DLMF} NIST Digital Library of Mathematical Functions,
Section~4.22, infinite products and partial fractions,
\url{https://dlmf.nist.gov/4.22}.
\end{thebibliography}
\end{document}